%% file: paper.tex
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15

\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{tikz}
\input{figures/style.tex}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Recovering nonlinear resistor laws from boundary current zeros},pdfauthor={Mark Gladden - GPT-6 Sol and Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Zer}{\mathcal Z}
\newcommand{\dd}{\,\mathrm d}
\title{Recovering nonlinear resistor laws from boundary current zeros}
\author{Mark Gladden - GPT-6 Sol and Astra 6.2\\[3pt]\normalsize EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can one identify nonlinear resistors without measuring a current magnitude? We prescribe all terminal voltages and observe only which terminal currents vanish. Suppose a network core has at least three accessible terminals and carries a nonzero terminal current for some input. Adding a ring of accessible degree-two corners between its accessible terminals then determines every ring law and the core's entire numerical boundary response up to one common positive factor. The core need not be planar or identifiable from its own response. On the three-by-three square grid with eight labeled perimeter terminals this identifies all twelve edge laws, even when the laws are arbitrary odd, continuous, strictly increasing bijections of the real line. The proof compares a two-current cancellation contour with its translate by a fixed core current. We also prove scale uniqueness on reduced trees with at least four boundary leaves from current signs, and classify the ambiguities for connected fully accessible simple graphs and for hidden stars. The data are exact and range over all real boundary voltages.
\end{abstract}

\section{What does a current zero measure?}

Three wires lead to an inaccessible junction. One sets the three outer
potentials and observes the directions of the terminal currents. Even
arbitrarily many such experiments cannot distinguish unit linear resistors
from resistors with law $t\mapsto t^3$. At the moment the first terminal
current vanishes, the junction is at the potential of the first terminal.
Only two currents remain to be balanced. At that fixed trial junction
potential, cubing the two terms preserves the sign of their sum. The
junction balance is strictly monotone in its potential, so its sign at
the observing leaf tells on which side the true junction potential lies. This ambiguity survives for all
choices of the three constitutive laws, not just the unit linear ones.

Now keep the junction inaccessible, put one extra terminal between each
consecutive pair of outer terminals, and join the new terminal to that
pair. The original terminals remain accessible. This slightly larger circuit
admits an experiment with three outward currents $1,-2,1$ at a single
terminal. Their sum is zero and the sum of their cubes is $-6$. The example
is worked out in Section~\ref{sec:grid}. More is true: vanishing alone,
at every port and for all inputs, identifies every law of this circuit
up to a common choice of current units. With four original terminals the
same construction gives the ordinary three-by-three square grid.

The main result, Theorem~\ref{thm:shell}, treats an arbitrary core rather
than a single hidden junction. A degree-two corner on the added ring
compares the currents on its two edges. Constant voltages at the core
terminals allow all the corners to be calibrated against one another.
What remains at this point is an unknown increasing change of current
scale. To determine its form, fix the core voltages and vary only the two
corners next to a single core terminal. A fixed but unknown core current
displaces the zero contour at that terminal. Comparing the displaced and
undisplaced contours makes addition observable on the common current
scale. The shell thus determines the core's response up to current units.
Determining the laws inside the core is a separate full-data inverse
problem.

Section~\ref{sec:basic} classifies fully accessible graphs and hidden
stars. Section~\ref{sec:trees} treats reduced trees, where leaves carrying
no current can fix the potentials at hidden vertices. Section~\ref{sec:control} separates exact identifiability
from finite numerical and perturbative checks.

\paragraph{Relation to earlier work.}
Curtis and Morrow~\cite{CM} recover resistors on rectangular networks
from numerical boundary measurements. Johnson's circular-planar theorem
\cite[Theorem~6.7 and Section~10]{Johnson} characterizes recoverability
of nonlinear conductors from the full boundary relation. Jekel's scaffold
theorem \cite[Theorem~9.1]{Jekel} likewise recovers edge functions from
full boundary behavior under a graph hypothesis. For the passive laws
considered here this relation is the graph of a single-valued response
map. In general its individual coordinate zero sets are less informative
than the relation itself. Nishimura's directed-current inverse problem
\cite[Definition~1.1]{Nishimura} also uses current patterns, but measures
the resulting currents as boundary potentials are varied. On the measurement
side, Luce and Tukey~\cite{LT} provide a classical precedent for recovering
additive scales from qualitative comparisons. The issue here is which
comparisons Kirchhoff balance actually exposes when the interior
potentials are unavailable.

\section{Network and data}\label{sec:data}

Let $V$ be the vertices of a finite undirected loopless network with
labeled boundary $B$ and interior $I=V\setminus B$. Every component meets
the boundary. The potential $v_b$ at each $b\in B$ is prescribed
independently. The law $F_e:\R\to\R$ of an edge is an odd, continuous,
strictly increasing bijection throughout the paper. Across $e=ij$ at
potentials $u_i,u_j$, the current directed from $i$ to $j$ is
$F_e(u_i-u_j)$. Currents leaving each interior vertex sum to zero.
The terminal current $J_b^F$ is the sum of currents from $b$ into its
incident edges. This convention fixes the signs in all formulas.

\begin{lemma}\label{lem:forward}
Each $v\in\R^B$ has a unique interior extension. The numerical boundary
response $v\mapsto J^F(v)$ is continuous, is odd, vanishes on constant
inputs, and satisfies $J^{aF}=a J^F$ for $a>0$.
\end{lemma}
\begin{proof}
Let $\Phi_e(t)=\int_0^t F_e(s)\dd s$. This is even, strictly convex,
nonnegative, and tends to infinity as $|t|\to\infty$. Minimize
$\sum_{e=ij}\Phi_e(u_i-u_j)$ over extensions of $v$. Two distinct
extensions differ in at least one edge drop, since their difference
vanishes on $B$ and a function constant on each edge is constant on each
component. Thus the energy is strictly convex on the interior variables.
If an interior potential is unbounded with boundary potentials bounded,
a path to the boundary contains an unbounded drop along a subsequence.
Finiteness then gives coercivity. A minimizer exists and its stationarity
equations are exactly Kirchhoff balance.

For a convergent sequence of boundary data the minimizing energies are
bounded by those of the extensions with all interior potentials zero.
The same path bound gives bounded interior potentials, and each
subsequential limit satisfies the equations at the limiting boundary
data. Uniqueness gives convergence of the entire sequence. The currents
are therefore continuous. Oddness follows by negating the solution, and
constant inputs extend constantly. Common scaling preserves balance and
scales every terminal current by $a$.
\end{proof}

The \emph{zero data} are the labeled sets
\[
       \Zer_b(F)=\{v\in\R^B:J_b^F(v)=0\},\qquad b\in B.
\]
One does not measure the interior potential, any nonzero magnitude, or even
the sign of a nonzero current. At each stimulus the \emph{sign data} also record the direction, through the maps
$v\mapsto\sgn J_b^F(v)$ including the value zero. Both data models admit
the common multiplier in Lemma~\ref{lem:forward}. Identifiability here
means uniqueness of a law family or response modulo its stated ambiguity,
with access to the entire data object. None of our constructions estimates
a zero set from finitely many queries.

\section{From zero data to the numerical core response}\label{sec:shell}

Take any core $H$ with interface $M_0,\dots,M_{n-1}$ as its entire
boundary, $n\ge3$. Write $K_i^F(m)$ for its numerical current at $M_i$ when
its interface potentials are $m=(m_0,\dots,m_{n-1})$. Add distinct,
accessible degree-two vertices $C_i$ and edges $M_i C_i,C_i M_{i+1}$,
with indices modulo $n$. The interface vertices are distinct. The resulting alternating ring is the
\emph{comparator shell}. All $2n$ vertices $M_i,C_i$ are boundary
vertices in the resulting network. Write $c_i$ for the potential of
$C_i$. There are no extra edges at $C_i$. Thus prescribing $(m,c)$ fixes
the interior core solution through $m$ alone. Figure~\ref{fig:contour}
shows the local experiment that reads a core current through cancellation.

\begin{figure}[htbp]
\centering\input{figures/shell-contours.tex}
\caption{At fixed interface voltages, changing two corner voltages varies
the shell currents $x,y$ independently while the core current $z$ stays
fixed. In the $F$-current coordinates of the proof, the terminal zero set
is $y=-x-z$, plotted for $z=0$ and $z=1$. These are exact comparison
coordinates, not measured current amplitudes.}
\label{fig:contour}
\end{figure}

\begin{theorem}[Comparator shell]\label{thm:shell}
Compare law families $F,G$ on this fixed labeled network. Suppose
$K_i^F(m)\ne0$ for at least one $i,m$. The zero data agree at all
$2n$ terminals if and only if there is one $a>0$ such that
\begin{align}
 G_e(t)&=aF_e(t) &&\text{for every shell edge $e$ and $t\in\R$,}
                  \label{eq:shell}\\
 K_i^G(m)&=aK_i^F(m) &&\text{for every $i$ and $m\in\R^n$.}
                  \label{eq:core}
\end{align}
In that case all numerical terminal currents of the enlarged network
are multiplied by $a$.
\end{theorem}
\begin{proof}
For each shell edge introduce the change of current coordinate
$h_e=G_e\circ F_e^{-1}$. It is an odd increasing homeomorphism. Since the
ends of every shell edge have prescribed potentials, the two compared
currents on it are related by $h_e$ at the same stimulus. We do not
make this inference on an interior core edge, since its voltage drop
can change. Oddness gives the same $h_e$ for either orientation of a
shell edge.

\smallskip\noindent\emph{Calibrate at a corner.}
Fix $c_i$. Independent variation of $m_i,m_{i+1}$ makes the two outward
$F$-currents at $C_i$ any desired $x,y$, by surjectivity. In particular
we can take $y=-x$. The current at $C_i$ then vanishes in both networks.
Writing $e,f$ for the two corner edges gives
$h_e(x)+h_f(-x)=0$ and hence $h_e=h_f$. Denote their common map by $h_i$.

\smallskip\noindent\emph{Transport the calibration around the ring.}
Make every $m_j$ equal. Both core responses then vanish identically at
this stimulus. At $M_i$ the shell currents $x,y$ can be chosen
independently by varying the two neighboring corner voltages
$c_{i-1},c_i$. When $x+y=0$ the $G$ balance reads
$h_{i-1}(x)+h_i(-x)=0$. Thus $h_{i-1}=h_i$, and one odd increasing
homeomorphism $h$ works on the entire ring.

\smallskip\noindent\emph{Read the displacement of a zero contour.}
Fix any $m$ and $i$. Put $z=K_i^F(m)$ and $z'=K_i^G(m)$. Neither
depends on the adjacent corners. Parametrize those corners by the two
$F$-currents leaving $M_i$. Equality of zero sets becomes
\begin{equation}
 x+y+z=0 \quad\Longleftrightarrow\quad h(x)+h(y)+z'=0,
 \qquad x,y\in\R.                                      \label{eq:balance}
\end{equation}
The parameters $x,y$ are a device for comparing two hypothetical law
families, not measured amplitudes. Substitution of $(0,-z)$ gives
$z'=h(z)$. Substituting $(x,-x-z)$ in the same contour gives
\begin{equation}
        h(x+z)=h(x)+h(z) \qquad(x\in\R)                 \label{eq:increment}
\end{equation}
for every $z$ attained at a core port.

\smallskip\noindent\emph{Determine the common unit.}
Choose $i,m^*$ with $b=K_i^F(m^*)\ne0$. Continuity and oddness along
$\tau m^*$, $-1\le\tau\le1$, put the interval $[-|b|,|b|]$ in the
range of that port. Given $y\in\R$, choose $N\ge1$ with $|y/N|\le|b|$.
Applying \eqref{eq:increment} $N$ times, first at $x$ and then starting at
zero, gives $h(x+y)=h(x)+Nh(y/N)=h(x)+h(y)$. On the rationals an
additive map equals multiplication by $h(1)$, and continuity extends that
identity to all reals. Strict increase implies $a=h(1)>0$.
Since $z'=h(z)$, this proves both \eqref{eq:shell} and \eqref{eq:core}.
Conversely those equations scale the sum at every $M_i$ and every $C_i$,
which proves the remaining assertions.
\end{proof}

The hypothesis that a core current is sometimes nonzero is equivalent
to two interface terminals lying in the same core component. If no
component contains two terminals, the solution on each component is
constant at its sole terminal voltage. Conversely, give two terminals in the same component
different voltages. Then the identity
\[
 \sum_i m_i K_i^F(m)
 =\sum_{e=jk}(u_j-u_k)F_e(u_j-u_k)>0
\]
follows by summing over vertices and using interior balance. At least one
port therefore carries nonzero current. Without such a current the shift
in \eqref{eq:balance} can disappear: on a ring with an edgeless core any
common odd increasing reparametrization of its edge currents preserves
every two-term cancellation.

\begin{corollary}[Transfer of a full-data inverse theorem]\label{cor:transfer}
If the full map $K$ determines all edge laws on the specified core in the
admissible class, then the zero data of the shell plus core determine every
law up to one positive multiplier, provided $K^F\not\equiv 0$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:shell}, the normalized core laws $G_e/a$ have
response $K^F$. They remain admissible, so full-data injectivity gives
$G_e/a=F_e$ for each core edge.
\end{proof}
Here the admissible class is the one fixed in Section~\ref{sec:data}. If one restricts
to a smaller class in the corollary, it must permit this normalization
or admit the corresponding projective uniqueness conclusion directly.
For example, Johnson's criterion is semicriticality of the medial
graph in the circular-planar setting~\cite[Theorem~6.7]{Johnson}.
Jekel's sufficient hypothesis is recoverability by
scaffolds~\cite[Theorem~9.1]{Jekel}. In each case it is the \emph{core}
that must satisfy the full-data criterion. Recovering a response is not the same as
recovering an arbitrary realization: two parallel edges between the same
vertices contribute only the sum of their laws. No added shell can
distinguish two decompositions with identical sums.

\section{The square grid and the hidden star}\label{sec:grid}

For the star core let $P_i$ denote the law on the spoke from $M_i$ to
the hidden center $U$. Given $m$, the potential $u$ there is determined by
$\sum_jP_j(m_j-u)=0$ and $K_i(m)=P_i(m_i-u)$.

\begin{lemma}[Full star map]\label{lem:starfull}
On a fixed labeled star with at least three leaves, the full numerical
boundary map determines each spoke law.
\end{lemma}
\begin{proof}
Compare stars with the same numerical map. Fix a spoke $i$ and a voltage
drop $t$. Choose two distinct other leaves $j,k$, set
\[
      m_i=t,\qquad m_j=P_j^{-1}(-P_i(t)),\qquad
      m_\ell=0\quad(\ell\notin\{i,j\}).
\]
These voltages put the first center at zero and give zero current at $k$.
The same current vanishes at $k$ in the other star. Since $m_k=0$ and its
law is injective, its center must also be at zero. The measured numerical
$i$-current in the two stars then equates their values at the drop $t$.
\end{proof}

\begin{corollary}[All twelve grid laws]\label{cor:grid}
On the three-by-three square grid, make all eight perimeter vertices
labeled terminals and the center the only hidden vertex. Equality of
terminal current zero data is equivalent to $G_e=aF_e$ on all twelve
edges for one $a>0$. More generally the same conclusion holds for an
$n$-spoke star with its comparator shell, for every $n\ge3$.
\end{corollary}
\begin{proof}
The four side midpoints are the $M_i$, the four corners are the $C_i$, and
the four remaining edges join the midpoints to the center. The star is
nontrivial. Apply Theorem~\ref{thm:shell}: all eight perimeter laws obtain the same
factor $a$, and the two four-spoke responses satisfy $K^G=aK^F$.
Divide every $G$ spoke law by $a$. This leaves its hub voltage unchanged
and gives precisely $K^F$ on the four midpoints.
Lemma~\ref{lem:starfull} now equates each normalized spoke law to its
$F$ counterpart. Thus the four spokes have the \emph{same} multiplier as
the perimeter, not a second one. Conversely, multiplying all twelve laws
by $a$ preserves every zero. The same two steps work for $n\ge3$.
\end{proof}

\begin{example}[Linear versus cubic, without measuring a magnitude]
Take $n=3$ or $4$, and set $m=(1,-1,0,\ldots,0)$, $c_0=3$, with all
other corner potentials zero. The center is zero with unit linear laws,
and also when every law is $t^3$, since the first two spoke currents
cancel. At $M_0$ the outgoing currents toward $C_{n-1},C_0,U$ are respectively
$1,-2,1$ in the linear network. The sum vanishes. In the cubic network
the sum is $1-8+1=-6$. The grid calculation is shown in Figure~\ref{fig:grid}.
The observed difference is a single bit at
$M_0$. A positive common factor could never change that bit.
\end{example}

\begin{figure}[htbp]
\centering\input{figures/grid-witness.tex}
\caption{One input distinguishes linear and cubic laws on the grid.
The number beside an open symbol is its prescribed voltage; the filled
hub has potential zero by balance in both networks. The table calculates
the three currents directed out of $M_0$; only whether their sum vanishes
is observed.}
\label{fig:grid}
\end{figure}

One might instead try to cancel all four perimeter contributions at
the midpoints before interrogating the isolated star. Even with unit
linear ring laws this requires $c_{i-1}+c_i=2m_i$ for all four $i$.
Their alternating sum forces $m_0-m_1+m_2-m_3=0$. This excludes generic
star inputs. The proof of Theorem~\ref{thm:shell} requires independent
control of just two neighboring corners at a time, with no constraint on
the currents at the other midpoints.

\section{Two- and three-term balances}\label{sec:basic}

We first record exactly what a current sign can distinguish when the
balance point itself is accessible, or can be made accessible by setting
a leaf current to zero.

\begin{proposition}[Fully accessible graphs]\label{prop:all}
Consider connected simple graphs on a fixed labeled set of at least two
vertices, all accessible. The sign data determine adjacency. On the
identified graph the law family is determined up to a positive multiplier
if and only if some vertex has degree at least three. For maximum degree
at most two, the exact ambiguity consists of common postcompositions
$F_e\mapsto h\circ F_e$ by an odd increasing homeomorphism $h$.
\end{proposition}
\begin{proof}
With all voltages other than $v_j$ fixed, $J_i$ does not depend on $v_j$
if $i,j$ are distinct nonneighbors. If they are adjacent, their single
edge makes $J_i$ tend to opposite infinities at the two extremes of $v_j$.
Thus the sign detects the edge.

Write $h_e=G_e\circ F_e^{-1}$. At any fixed vertex its incident currents
can be chosen independently by setting the voltages of its distinct
neighbors. Make two of them $x,-x$ and the others zero. Equality of
the zero reading implies equality of the corresponding two maps $h_e$.
Connectedness propagates the comparison to all edges. For a single
edge there is just one map to begin with. At a vertex with at least
three neighbors impose $x,y,-x-y$, with remaining currents zero. The
common $h$ satisfies $h(x+y)=h(x)+h(y)$ and is a positive multiplier.
Conversely, at a degree-one vertex $h$ preserves the sign, and at a
degree-two vertex
\[
          x+y>0\iff x>-y\iff h(x)>-h(y).
\]
The same holds for equality. Hence arbitrary $h$ as in the statement
preserves every sign when all degrees are at most two. The choice
$h(t)=t^3$ is not a scalar on the range of any edge.
\end{proof}

\begin{proposition}[Hidden star threshold]\label{prop:starsign}
For a star with $d\ge2$ boundary leaves and hidden center the sign at
leaf $i$ is
\begin{equation}
    \sgn J_i=\sgn\!\left(\sum_{j\ne i}F_j(v_i-v_j)\right).
                                                        \label{eq:star}
\end{equation}
For $d=2$ the signs are independent of both laws. For $d=3$ the exact
ambiguity is common postcomposition by an odd increasing homeomorphism.
For $d\ge4$ it reduces to a positive multiplier.
\end{proposition}
\begin{proof}
The strictly increasing balance function $s\mapsto\sum_j F_j(s-v_j)$
has its unique zero at the hub potential $u$. Its value at $s=v_i$ has
the sign of $v_i-u$ and is the sum in \eqref{eq:star}. For two leaves
the sole term gives the sign of their voltage difference. For $d\ge3$
any two spokes $j,k$ can be compared at a distinct observing leaf $i$:
set all drops in \eqref{eq:star} to zero except those for $j,k$, and
choose their terms to be $x,-x$. This gives $h_j=h_k$ as in
Proposition~\ref{prop:all}. For $d=3$ the two-term inequality in that
proof gives the converse. For $d\ge4$ a fourth leaf can observe three
chosen terms. Their cancellation forces the common transformation to
be additive and hence a positive multiplier. Lemma~\ref{lem:forward}
gives the converse.
\end{proof}

The four terminals of the fully accessible four-cycle therefore do not
suffice for scale recovery. Conversely, the three-terminal hidden star,
whose own sign data have an infinite-dimensional ambiguity, becomes
recoverable from zeros once the shell is added. The number of ports alone
does not describe the effect.

\section{Reduced trees with inaccessible branch points}\label{sec:trees}

A \emph{reduced} tree has no interior vertex of degree two, and we take
its boundary to consist exactly of its leaves. Currents on a tree are
particularly useful trial variables. Prescribe a signed current to each
oriented edge, with reversed orientation reversing its sign, and assume
the assignments sum to zero at every interior vertex. Choose one vertex
potential and integrate the drops $F_e^{-1}(q_e)$ along the tree. There
is a unique path for each integral, so there is no cycle consistency
condition. The resulting leaf voltages realize the specified currents
by Lemma~\ref{lem:forward}. This device constructs a stimulus in the
$F$-network; it does not assert that the $G$-network carries the same
currents at that stimulus.

\begin{lemma}[A quiet branch pins its attachment]\label{lem:quiet}
Let a component attached to a vertex $p$ by one tree edge contain
no boundary vertices except original leaves. If every such leaf carries
zero current, every edge of that branch, including the attachment edge,
carries zero current. In particular $p$ has the potential of any leaf
of the branch.
\end{lemma}
\begin{proof}
Root the branch at $p$. Cut any branch edge. On the side away from $p$
sum the vertex balances, including the known zero currents of all leaves
there. The internal edge contributions cancel in opposite pairs. The
only remaining contribution is that through the cut edge, which must
vanish. The edge law vanishes only at zero drop. Equality of potentials
follows along the path to any branch leaf.
\end{proof}

\begin{theorem}[Hidden tree]\label{thm:tree}
Let $T$ be a fixed reduced tree with at least four labeled leaves.
Identical boundary current signs for all leaf voltages imply
$G_e=aF_e$ on every edge for one $a>0$, and all such multipliers
preserve the sign data.
\end{theorem}
\begin{proof}
First synchronize the changes $h_e=G_e\circ F_e^{-1}$. Choose two leaves
and orient the path $P$ from the first to the second. Send arbitrary
current $q$ down $P$ and zero current down every other edge. Integrating
in the first network gives an input. All leaves off $P$ then have zero
current in both networks. Each interior vertex on $P$ has an off-path
branch, since it has degree at least three. Lemma~\ref{lem:quiet} fixes
its potential to that of an off-path leaf in both networks. Consequently
the drop on each path edge agrees in the two solutions. Its $G$-current
equals $h_e(q)$, with orientations consistent along the path. The
branches are quiet and conservation makes this value constant along
$P$. Any two distinct edges lie on a leaf-to-leaf path: extend the
minimal path spanning them at both ends until it reaches leaves. Varying
$q$ shows that all edges share one map $h$.

If there is only one interior vertex the result now follows from
Proposition~\ref{prop:starsign}. Otherwise choose neighboring interior
vertices $p,r$. From $p$ choose three paths to three leaves in distinct
branches of $T-p$, with the third path passing through $r$. Direct
the arms outwards from $p$ with respective signed currents $x,y,z$,
where $x+y+z=0$, and set every other edge
current to zero. The three arms are disjoint except at $p$, and this
flow is realized by a first-network input.

Every interior vertex on an arm other than $p$ has two arm edges and a
quiet side branch. By the lemma it is pinned in both solutions, as are
the terminal endpoints. In particular $r$ and the next vertex on its
arm are pinned. In the second network the edge from $r$ to its successor
therefore carries $h(z)$. The side branches at $r$ carry zero, so the
current from $p$ to $r$ is also $h(z)$. Its law is $h\circ F_{pr}$;
injectivity gives the drop $F_{pr}^{-1}(z)$ from $p$ to $r$. The already
known potential at $r$ now pins $p$. All three first arm edges have
their original drops and hence carry $h(x),h(y),h(z)$ in the second
network. Any unused branches at $p$ are quiet. Balance gives
$h(x)+h(y)+h(z)=0$ for every zero-sum triple. As before this implies
$h(t)=at$, $a>0$. The converse follows from common scaling.
\end{proof}

\paragraph{The four-leaf quartet in coordinates.}
To see explicitly how a degree-three branch point acts when no
degree-four vertex is present, attach leaves $0,1$ to a hidden vertex
$A$ and leaves $2,3$ to a hidden vertex $D$. Orient the pendant currents
$q_0,\dots,q_3$ toward the interior and $q_4$ from $A$ to $D$. The
balances are
\begin{equation}
             q_0+q_1=q_4,\qquad q_2+q_3+q_4=0.          \label{eq:quart}
\end{equation}
To compare $h_0,h_1$, realize $(q_0,q_1,q_2,q_3,q_4)=(s,-s,0,0,0)$
with $v_2=v_3=t$. In both networks $J_2=0$ forces $u_D=t$.
Leaf 3 then also has zero drop, so balance at $D$ forces the bridge
current to vanish and $u_A=t$. Balance at $A$ gives
$h_0(s)=h_1(s)$. Interchanging the two halves gives $h_2=h_3$. An experiment
with $q_0=q_2=0$, $q_1=q_4=s$, $q_3=-s$ pins $A$ and $D$ separately
and propagates the single map to the bridge. Finally realize
$q_0=0,q_1=q_4=z,q_2=x,q_3=y$ with $x+y+z=0$. In the comparison
network $A$ is pinned. Its first balance determines the bridge
current to be $h(z)$ and thus pins $D$ as well. The second balance then
forces additivity. This is why the obstruction for a solitary
three-leaf star does not persist when two hidden three-valent vertices
are joined and the remaining four leaves are accessible.

Figure~\ref{fig:quartet} shows the last pinning step after the
edge reparametrizations have been synchronized.
\begin{figure}[htbp]
\centering\input{figures/quartet.tex}
\caption{The four-leaf quartet with $x+y+z=0$ in the first network.
Arrows give reference orientations for signed currents, not their actual
directions. The dashed edge carries zero and pins the left hidden vertex
in both networks. Panel (b) follows the comparison network.}
\label{fig:quartet}
\end{figure}

\begin{samepage}
The reduced-tree hypothesis excludes a full-data ambiguity. Across two
edges in series at an inaccessible degree-two vertex, one sees only the
sum $F_1^{-1}(q)+F_2^{-1}(q)$, not its individual terms.
\end{samepage}

\section{Linear comparisons and controls}\label{sec:control}

\subsection{The projective linear response}
For positive ohmic laws $F_e(t)=a_et$ the response is $J(v)=\Lambda v$,
where $\Lambda$ is the symmetric Schur complement of the interior graph
Laplacian block. For a connected network with at least two terminals,
every row is nonzero and the graph of the nonzero off-diagonal entries
is connected. Indeed $\Lambda\boldsymbol 1=0$, and the energy identity
for the linear problem gives $\ker\Lambda=\mathrm{span}\{\boldsymbol1\}$.
A disconnected support graph would give a block decomposition and
another vector in the kernel, constant separately on its blocks.

A row's sign data determine its oriented linear functional up to a
positive factor: its zero hyperplane determines the normal line, and
the sign selects an orientation. If $\widetilde\Lambda$ is a second such
response, then $\widetilde\Lambda_{ij}=d_i\Lambda_{ij}$ with $d_i>0$.
Symmetry equates $d_i,d_j$ wherever $\Lambda_{ij}\ne0$. Connectedness
gives a single multiplier. Thus the linear analogue requires no shell to
read the matrix up to scale. It is the matrix, not necessarily its
internal factorization, that this argument identifies.

For example, in the grid let $a_i$ denote the four spoke conductances and
$S=\sum_i a_i$. Off-diagonal matrix entries between midpoints give
$w_{ij}=-\Lambda_{M_i M_j}=a_i a_j/S$. Therefore
$\sqrt{w_{ij}w_{ik}/w_{jk}}=a_i/\sqrt S$ for any distinct $i,j,k$.
Summing these four recovered quantities gives $\sqrt S$, so their
products with this sum recover the $a_i$. Each perimeter conductance is
just the negative corner--midpoint entry for its edge. This is a linear
full-data check on the geometry of Corollary~\ref{cor:grid}.

\subsection{An exact infinitesimal check on the quartet}
For an independent check consider the unit ohmic quartet and formal
first-order law changes $F_e(t)=t+\varepsilon b_e t^p$ for a fixed odd
integer $p\ge3$. The calculation is at the ordinary linear solution for
each fixed boundary input, where the interior Kirchhoff Jacobian is
invertible. It concerns the necessary condition $\dot J_i=0$ at every
stimulus with unperturbed $J_i=0$. It needs no assertion of global
passivity of a signed polynomial perturbation at finite $\varepsilon$.

\begin{proposition}
No nonzero vector $(b_0,\ldots,b_4)$ satisfies this first-order condition
on all four terminal zero hyperplanes of the unit quartet.
\end{proposition}
\begin{proof}
Use the conventions in \eqref{eq:quart} and impose the unperturbed
currents $q_0=0$, $q_1=q_4=s$, $q_2=x$, $q_3=y$, where
$s=-x-y$. All these inputs are realizable on the tree. Let $\dot u,\dot w$
be the first variations at $A,D$, respectively. Zero first variation at
port $0$ gives $\dot u=0$. The first balance then yields
$b_1s^p=b_4s^p-\dot w$. In the second balance the two pendant
variations are $b_2x^p-\dot w$ and $b_3y^p-\dot w$ and the incoming
bridge variation is $b_1s^p$. Hence
\[
         b_2x^p+b_3y^p+(3b_1-2b_4)(-x-y)^p=0
                       \qquad(x,y\in\R).
\]
The coefficient of $x^{p-1}y$ is $-p(3b_1-2b_4)$, so
$3b_1=2b_4$; the pure powers then give $b_2=b_3=0$.
Interchange the two halves: at port $2$, take $q_2=0$,
$q_0=x$, $q_1=y$, $q_4=x+y$, $q_3=-x-y$.
The reversed bridge changes sign, as does its odd-power correction, and
the resulting identity is
\[
 b_0x^p+b_1y^p+(3b_3-2b_4)(-x-y)^p=0.
\]
The same coefficient comparison gives $b_0=b_1=0$ and $3b_3=2b_4$.
It follows that $b_4=0$. This argument works separately for each odd
$p\ge3$; it is not an assertion about arbitrary perturbations at arbitrary
backgrounds.
\end{proof}

At general positive ohmic weights the numerical test for this necessary
condition is explicit. With oriented incidence matrix $N$ (positive at
the source), let $L=N\operatorname{diag}(a)N^\mathsf T$,
$d=N^\mathsf Tu$ at the linear extension, and use subscripts for the
boundary and interior blocks. Differentiating interior balance and
eliminating the interior voltage variation gives
\[
 \dot J_B =
 \big(N_B-L_{BI}L_{II}^{-1}N_I\big)\operatorname{diag}(d_e^p)b.
\]
For no interior the parenthesis is simply $N_B$. Each stimulus in a
port's zero hyperplane supplies one row. At unit quartet weights the
following five rational cubic tests give determinant
$-67473/25000000$ with the edge order and orientations of
\eqref{eq:quart}:
\[
\begin{array}{crrrr}\toprule
 \text{port}&v_0&v_1&v_2&v_3\\\midrule
 0&9/5&1&3&3\\
 1&3&2&0&1\\
 2&1&-1&-3/5&-1\\
 3&-3&-2&-1&-8/5\\
 0&0&0&-3&3\\\bottomrule
\end{array}
\]
Exact rational tests at $p=5,7$ also give rank five. For the weighted
grid, numerical row sets built from one hundred probes on each terminal
hyperplane had rank twelve for $p=3,5$, using a relative singular-value
threshold of $10^{-10}$. At $p=3$ the corresponding three-star and
four-cycle row sets had ranks two of three and three of four. In both
cases $b_e=a_e^3$ is the common cubic change of current coordinate.
These tests at particular backgrounds do not provide global
identifiability, even when a sampled matrix has full rank.

\subsection{Nonlinear forward checks}
For the exact witness in Section~\ref{sec:grid}, a separate forward
calculation gives the zero and the value $-6$ for both shell sizes.
In 1,000 fixed-seed trials per size the signs were unchanged under
a factor of $2.5$ on all linear laws. Replacing each unit law by $t^3$
changed at least one sign on 84 three-spoke inputs and on 104 four-spoke
inputs. Here both the corner and midpoint voltages were drawn uniformly
from $[-3,3]$ and currents of magnitude less than $10^{-8}$ were treated
as zero for this floating-point check only.

As another contrast, the plain weighted three-star gave no sign mismatch
in 20,000 Gaussian voltage trials under $a_et\mapsto(a_et)^3$, while the
plain weighted four-star gave 2,808. At unit four-star weights the first
leaf of the input $(-0.1,1,1,-2)$ has negative linear current and positive
cubic current: the two hub potentials are $-0.025$ and approximately
$-0.32686$. On a quartet with weights $(0.8,1.1,1.3,0.9,1.5)$ the same
postcomposition changed a sign on 423 of 5,000 Gaussian trials.
These comparisons check specific alternatives only. Random inputs do
not sample an exact zero contour with positive probability in these
examples. In particular the mismatch counts are not a validation
protocol for recovering arbitrary laws under binary observations.

\section{Scope}
The shell result depends on access to the core interface \emph{as well as}
the new corners. The tests require independent real terminal voltages,
and the data consist of whole labeled zero contours, not a list of
approximately zero readings. One nonzero port response supplies a neighborhood of
current increments, with no lower bound on its width uniform over law
families. Our proof gives neither a stability modulus nor a finite-query
algorithm. It allows zero derivative at the origin and even
nondifferentiable laws, but does not treat saturation, offsets or
hysteresis. The hidden topology is fixed. The shell construction is
sufficient and not a characterization of recoverable cyclic networks.
No continuum boundary-flux statement follows.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed research and validation methods, and oversaw the
work. GPT-6 Sol assisted with the mathematical research and checks. Astra
6.2 assisted with manuscript preparation, proof exposition, citation
checks and computational replay. The results are presented with written
proofs. No independent human proof verification or formalization is
claimed.

\end{document}

%% file: figures/style.tex
\definecolor{netink}{HTML}{263743}
\definecolor{portblue}{HTML}{185D74}
\definecolor{fluxrust}{HTML}{994B28}
\definecolor{netmuted}{HTML}{475B64}
\definecolor{netpale}{HTML}{E9F1F2}
\tikzset{
  net/.style={draw=netink,line width=.95pt,line cap=round,line join=round},
  pipe/.style={draw=portblue,line width=1.25pt,line cap=round},
  port/.style={circle,draw=portblue,line width=1.15pt,fill=white,inner sep=0pt,minimum size=5.7pt},
  hidden/.style={circle,draw=netink,fill=netink,inner sep=0pt,minimum size=5.7pt},
  corner/.style={rectangle,draw=portblue,line width=1pt,fill=white,inner sep=0pt,minimum size=5.3pt},
  pane/.style={anchor=west,font=\sffamily\small\bfseries\boldmath,text=netink,inner sep=0pt},
  sym/.style={font=\small,text=netink,inner sep=1pt},
  smallnote/.style={font=\sffamily\footnotesize,text=netmuted,inner sep=1pt},
  sense/.style={->,draw=fluxrust,line width=1pt,>=stealth},
  graph/.style={x=1cm,y=1cm,line cap=round,line join=round},
}

%% file: figures/shell-contours.tex
% Exact Kirchhoff contours; a fragment of the ring, not an electrical model of H.
\begin{tikzpicture}[graph]
  \path[use as bounding box] (-.15,-.25) rectangle (15.2,3.88);
  \node[pane] at (0,3.62) {(a) Vary two adjacent corners};
  \node[pane] at (7.58,3.62) {(b) Zero contours in current coordinates};
  \draw[netmuted!35,thin] (7.18,-.03)--(7.18,3.26);
  \draw[pipe] (.86,2.43)--(6.15,2.43);
  \draw[pipe,densely dotted] (.2,2.43)--(.86,2.43) (6.15,2.43)--(6.8,2.43);
  \node[corner] at (.86,2.43) {}; \node[corner] at (6.15,2.43) {};
  \node[sym,above] at (.86,2.65) {$C_{i-1}$}; \node[sym,above] at (6.15,2.65) {$C_i$};
  \node[sym,above] at (3.50,2.65) {$M_i$};
  \draw[net] (3.5,2.43)--(3.5,.98);
  \draw[sense] (2.98,2.64)--(1.66,2.64) node[midway,above,sym] {$x$};
  \draw[sense] (4.04,2.64)--(5.36,2.64) node[midway,above,sym] {$y$};
  \draw[sense] (3.72,2.18)--(3.72,1.22) node[midway,right,sym] {$z=K_i^F(m)$};
  \node[port] at (3.5,2.43) {};
  \draw[draw=netmuted,fill=netpale,rounded corners=2pt] (1.99,.37) rectangle (5.01,.98);
  \node[smallnote] at (3.5,.67) {fixed core input $m$};
  % Equal scale on both current axes.
  \begin{scope}[shift={(10.94,1.77)},x=.76cm,y=.76cm]
  \draw[->,netmuted!75,>=stealth,thin] (-2.4,0)--(2.48,0) node[right,sym] {$x$};
  \draw[->,netmuted!75,>=stealth,thin] (0,-2.32)--(0,2.0) node[below right,sym] {$y$};
  \draw[portblue,line width=1.08pt,dashed] (-1.75,1.75)--(1.78,-1.78);
  \draw[fluxrust,line width=1.28pt] (-2.12,1.12)--(1.12,-2.12);
  \fill[portblue] (0,0) circle (1.5pt);
  \fill[fluxrust] (0,-1) circle (1.75pt);
  \node[sym,anchor=south west] at (.04,.02) {$0$};
  \node[sym,anchor=north east] at (-.07,-1.04) {$-1$};
  \end{scope}
  \draw[portblue,dashed,line width=1pt] (13.53,2.71)--(14.13,2.71);
  \node[smallnote,right] at (14.18,2.71) {$z=0$};
  \draw[fluxrust,line width=1.2pt] (13.53,2.06)--(14.13,2.06);
  \node[smallnote,right] at (14.18,2.06) {$z=1$};
\end{tikzpicture}

%% file: figures/grid-witness.tex
% Grid stimulus of the linear-vs-cubic example; the table is exact.
\begin{tikzpicture}[graph]
  \path[use as bounding box] (-.1,-.27) rectangle (12.8,4.64);
  \node[pane] at (0,4.39) {(a) Boundary voltages and the hidden hub};
  \node[pane] at (7.6,4.39) {(b) Outgoing current at $M_0$};
  \draw[netmuted!35,thin] (7.18,.07)--(7.18,4.03);
  \draw[pipe] (1.7,.47) rectangle (5.02,3.43);
  \draw[net] (3.36,.47)--(3.36,3.43) (1.7,1.95)--(5.02,1.95);
  \foreach \a/\b in {1.7/.47,1.7/3.43,5.02/.47,5.02/3.43}
    \node[corner] at (\a,\b) {};
  \foreach \a/\b in {3.36/3.43,5.02/1.95,3.36/.47,1.7/1.95}
    \node[port] at (\a,\b) {};
  \node[hidden] at (3.36,1.95) {};
  \node[sym,above] at (1.7,3.6) {$C_3:0$};
  \node[sym,above] at (3.36,3.6) {$M_0:1$};
  \node[sym,above] at (5.02,3.6) {$C_0:3$};
  \node[sym,right] at (5.16,1.95) {$M_1:-1$};
  \node[sym,below] at (5.02,.29) {$C_1:0$};
  \node[sym,below] at (3.36,.29) {$M_2:0$};
  \node[sym,below] at (1.7,.29) {$C_2:0$};
  \node[sym,left] at (1.55,1.95) {$M_3:0$};
  \node[sym,anchor=north west] at (3.43,1.89) {$U:0$};
  \node[anchor=north west,inner sep=0pt,text=netink] at (7.85,3.68) {
    \renewcommand{\arraystretch}{1.16}
    \begin{tabular}{@{}lrr@{}}
       \toprule
       \textsf{\small Toward} & $F(t)=t$ & $G(t)=t^3$\\
       \midrule
       $C_3$ & $1$ & $1$\\
       $C_0$ & $-2$ & $-8$\\
       $U$   & $1$ & $1$\\
       \midrule
       \textsf{\small Sum} & $\mathbf{0}$ & $\mathbf{-6}$\\
       \bottomrule
    \end{tabular}};
\end{tikzpicture}

%% file: figures/quartet.tex
% Fixed four-leaf quartet; arrows give reference orientation, not positive flow.
\begin{tikzpicture}[graph]
  \path[use as bounding box] (-.12,-.12) rectangle (15.15,3.24);
  \node[pane] at (0,3.01) {(a) A zero leg pins $A$};
  \node[pane] at (7.6,3.01) {(b) How the second pin follows};
  \draw[netmuted!35,thin] (7.18,.07)--(7.18,2.66);
  \draw[net,dashed] (.55,2.33)--(2.16,1.34);
  \draw[net] (.55,.32)--(2.16,1.34)--(4.48,1.34)--(6.1,2.33) (4.48,1.34)--(6.1,.32);
  \draw[sense] (1.03,.62)--(1.72,1.06);
  \draw[sense] (2.74,1.34)--(3.87,1.34);
  \draw[sense] (5.72,2.1)--(4.99,1.65);
  \draw[sense] (5.72,.56)--(4.99,1.02);
  \foreach \a/\b/\k in {.55/2.33/0,.55/.32/1,6.1/2.33/2,6.1/.32/3}
    \node[port] at (\a,\b) {};
  \node[sym,left] at (.44,2.33) {$0$};\node[sym,left] at (.44,.32) {$1$};
  \node[sym,right] at (6.21,2.33) {$2$};\node[sym,right] at (6.21,.32) {$3$};
  \node[hidden] at (2.16,1.34) {}; \node[hidden] at (4.48,1.34) {};
  \node[sym,above] at (2.16,1.49) {$A$};\node[sym,above] at (4.48,1.49) {$D$};
  \node[sym,above] at (1.12,2.09) {$0$};
  \node[sym,below] at (1.49,.72) {$z$};
  \node[sym,above] at (3.29,1.43) {$z$};
  \node[sym,above] at (5.51,2.03) {$x$};
  \node[sym,below] at (5.51,.64) {$y$};
  \node[sym,anchor=west] at (7.66,2.23) {$J_0=0\quad\Longrightarrow\quad u_A=v_0$.};
  \node[sym,anchor=west] at (7.66,1.52) {Balance at $A$ fixes the bridge current $h(z)$.};
  \node[sym,anchor=west] at (7.66,.83) {The bridge drop then fixes $u_D$; balance gives};
  \node[sym,anchor=west] at (7.66,.27) {$h(x)+h(y)+h(z)=0$.};
\end{tikzpicture}